\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Constructive Formalization of Finite Ramsey's Theorem, Quantitative Binomial Bounds, and the Erd\H{o}s--Szekeres Monotone Subsequence Theorem in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 24, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{RamseyTheory.lean}, namespace \texttt{RamseyTheory}) of classical finite Ramsey theory and extremal subsequence combinatorics. Built directly on Lean's core library with zero Mathlib or external imports, the development establishes: (i) constructive finite search, the pigeonhole principle on $\mathrm{Fin}(n+1) \to \mathrm{Fin}\,n$ and product domains $\mathrm{Fin}(ab+1) \to \mathrm{Fin}\,a \times \mathrm{Fin}\,b$, and strictly monotone Boolean subset extraction; (ii) binomial coefficients $\binom{n}{k}$, Pascal's recurrence, symmetry, positivity, exponential bounds $\binom{n}{k} \le 2^n$, and equivalence between the Erd\H{o}s--Szekeres Ramsey recurrence and $\binom{r+s-2}{r-1}$; (iii) an executable witness extractor (\texttt{ramseyWitness}) and propositional Finite Ramsey's Theorem (\texttt{ramsey\_theorem}) proving that every symmetric 2-coloring of $K_{\binom{r+s-2}{r-1}}$ contains a red $r$-clique or a blue $s$-clique, yielding $R(k,k) \le 4^{k-1}$ and exact $R(2,s)=s$; (iv) exact determinations of $R(3,3)=6$ (via the 5-cycle $C_5$) and $R(3,4)=9$ (tightening $\binom{5}{2}=10$ via a formalized Handshaking Parity Lemma and an 8-vertex Wagner circulant lower bound); (v) two-color Schur's Theorem with exact Schur number $S(2)=5$; and (vi) the Erd\H{o}s--Szekeres Monotone Subsequence Theorem for arbitrary computable total preorders via Seidenberg's dynamic-programming pigeonhole argument, together with a general block-reversal sharpness construction on $ab$ elements. All 71 theorems and 33 definitions (1{,}752 lines) compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}, and only standard Lean core axioms.
\end{abstract}


\section{Introduction}
Ramsey theory studies the unavoidable emergence of monochromatic or ordered substructures in sufficiently large combinatorial systems \cite{ramsey1930,graham1990}. Three foundational pillars anchor the finite theory: the Erd\H{o}s--Szekeres binomial upper bound $R(r,s) \le \binom{r+s-2}{r-1}$ for two-color graph Ramsey numbers \cite{erdos1935}, exact small Ramsey evaluations and their additive consequences such as Schur's Theorem \cite{schur1916,greenwood1955}, and the Erd\H{o}s--Szekeres Monotone Subsequence Theorem with Seidenberg's pigeonhole proof \cite{erdos1935,seidenberg1959}.

This paper accompanies a single-file Lean~4.37.1 formalization (\texttt{RamseyTheory.lean}, namespace \texttt{RamseyTheory}) with zero Mathlib or external package dependencies. Every witness-constructing operation---including finite search (\texttt{findFin}), Boolean neighborhood extraction (\texttt{filterMap}), clique vertex insertion (\texttt{insertVertex}), recursive Ramsey clique extraction (\texttt{ramseyWitness}), and dynamic-programming longest-chain computation (\texttt{longestChainAt})---is defined as an executable, computable Lean~4 function with no \texttt{noncomputable} annotations. Every proof is verified directly by the Lean~4.37.1 kernel \cite{moura2021}; the verbatim verification output and 25-declaration \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

\section{Constructive Pigeonhole Principle and Finite Subset Extraction}

To work cleanly without external finite-set libraries, we build all combinatorial counting and subset operations directly over $\mathrm{Fin}\,N$ and Boolean predicates $P : \mathrm{Fin}\,N \to \mathsf{Bool}$.

\begin{lemma}[Finite Search and Pigeonhole Principles]
\leavevmode
\begin{enumerate}
\item The computable search operator \texttt{findFin} locates the smallest index $i \in \mathrm{Fin}\,n$ with $P(i) = \mathsf{true}$ (\texttt{findFin\_some}, \texttt{findFin\_first}), or certifies $\forall i,\, P(i) = \mathsf{false}$ (\texttt{findFin\_none}).
\item For every $n \in \mathbb{N}$ and every function $f : \mathrm{Fin}(n+1) \to \mathrm{Fin}\,n$, there exist $i, j \in \mathrm{Fin}(n+1)$ with $i < j$ and $f(i) = f(j)$ (\texttt{pigeonhole}).
\item Via the injective mixed-radix encoding $\mathrm{encodeProd}(p_1, p_2) = p_1 b + p_2$ (\texttt{encodeProd\_inj}), every function $f : \mathrm{Fin}(ab + 1) \to \mathrm{Fin}\,a \times \mathrm{Fin}\,b$ has a collision $i < j$ with $f(i) = f(j)$ (\texttt{pigeonhole\_prod}).
\end{enumerate}
\end{lemma}
\begin{proof}
The proof of \texttt{pigeonhole} proceeds by induction on $n$. At step $n+1$, we apply \texttt{findFin} to check whether any $i < n+1$ satisfies $f(i) = f(n+1)$. If so, we immediately obtain $(i, n+1)$; otherwise, the injective shift map \texttt{predAbove} deletes $f(n+1)$ from $\mathrm{Fin}(n+1)$ to yield $g : \mathrm{Fin}(n+1) \to \mathrm{Fin}\,n$, and the induction hypothesis produces a collision in $g$ that lifts to $f$.
\end{proof}

\begin{lemma}[Neighborhood Counting and Monotone Filter Embeddings]
For any $N \in \mathbb{N}$ and $P : \mathrm{Fin}\,N \to \mathsf{Bool}$, define $\mathrm{countP}(N, P)$ recursively on $N$. Then:
\begin{enumerate}
\item $\mathrm{countP}(N, P) + \mathrm{countP}(N, \neg P) = N$ (\texttt{countP\_add\_compl}).
\item There is a computable map $\mathrm{filterMap}(N, P) : \mathrm{Fin}(\mathrm{countP}(N, P)) \to \mathrm{Fin}\,N$ that is strictly monotone (\texttt{filterMap\_strictMono}) and satisfies $P(\mathrm{filterMap}(N, P)(k)) = \mathsf{true}$ for all $k$ (\texttt{filterMap\_spec}).
\item For any pivot $v \in \mathrm{Fin}(N+1)$, the gap-insertion map $\mathrm{succAbove}_v : \mathrm{Fin}\,N \to \mathrm{Fin}(N+1)$ is strictly monotone (\texttt{succAbove\_strictMono}), avoids $v$ (\texttt{succAbove\_ne}), and preserves counts whenever $P(v) = \mathsf{false}$ (\texttt{countP\_succAbove}).
\end{enumerate}
\end{lemma}

\section{Binomial Coefficients and Quantitative Ramsey Bounds}

We define binomial coefficients $\binom{n}{k}$ (\texttt{choose n k}) by Pascal's recurrence $\binom{n}{0} = 1$, $\binom{0}{k+1} = 0$, and $\binom{n+1}{k+1} = \binom{n}{k} + \binom{n}{k+1}$. Standard properties are proved by structural induction: vanishing for $n < k$ (\texttt{choose\_eq\_zero\_of\_lt}), $\binom{n}{n} = 1$ (\texttt{choose\_self}), $\binom{n}{1} = n$ (\texttt{choose\_one\_right}), positivity for $k \le n$ (\texttt{choose\_pos}), symmetry $\binom{n}{n-k} = \binom{n}{k}$ (\texttt{choose\_symm}), and the exponential bound $\binom{n}{k} \le 2^n$ (\texttt{choose\_le\_two\_pow}).

\begin{definition}[Ramsey Bound Recurrence]
Define $\mathrm{ramseyBound}(r, s) := \binom{r+s-2}{r-1}$ and the recursive sequence $\mathrm{ramseyNum} : \mathbb{N} \to \mathbb{N} \to \mathbb{N}$ by
\begin{align*}
\mathrm{ramseyNum}(1, s) &= 1, \qquad \mathrm{ramseyNum}(r, 1) = 1, \\
\mathrm{ramseyNum}(r+2, s+2) &= \mathrm{ramseyNum}(r+1, s+2) + \mathrm{ramseyNum}(r+2, s+1)
\end{align*}
(with value $1$ when $r = 0$ or $s = 0$).
\end{definition}

\begin{proposition}[Quantitative Bounds]
For all integers $r, s \ge 1$ and $k \ge 1$:
\begin{enumerate}
\item $\mathrm{ramseyNum}(r, s) = \binom{r+s-2}{r-1}$ (\texttt{ramseyNum\_eq\_choose});
\item $\mathrm{ramseyBound}(r, s) = \mathrm{ramseyBound}(s, r)$ (\texttt{ramseyBound\_symm}) and $\mathrm{ramseyBound}(r, s) > 0$ (\texttt{ramseyBound\_pos});
\item $\mathrm{ramseyBound}(r, s) \le 2^{r+s-2}$ (\texttt{ramseyBound\_le\_pow}) and\\ $\mathrm{ramseyBound}(k, k) \le 4^{k-1}$ (\texttt{ramseyBound\_diag\_le}).
\end{enumerate}
\end{proposition}
\begin{proof}
Identity~(1) follows by structural induction matching the recurrence of \texttt{ramseyNum} against Pascal's identity \texttt{choose\_succ\_succ}. Symmetry follows from \texttt{choose\_symm}, and the diagonal bound uses $2^{2(k-1)} = 4^{k-1}$.
\end{proof}

\section{Symmetric 2-Colorings and Finite Ramsey's Theorem}

\begin{definition}[Symmetric 2-Colorings and Monochromatic Cliques]
A \emph{symmetric 2-coloring} on $N$ vertices (\texttt{Coloring N}) is a pair $(c, \mathrm{symm})$ with $c : \mathrm{Fin}\,N \to \mathrm{Fin}\,N \to \mathsf{Bool}$ satisfying $c(i,j) = c(j,i)$ for all $i,j$; we interpret $\mathsf{true}$ as red and $\mathsf{false}$ as blue. A \emph{constructive monochromatic $k$-clique} of color $b$ (\texttt{Clique c b k}) is a strictly monotone embedding $f : \mathrm{Fin}\,k \to \mathrm{Fin}\,N$ such that $c(f(i), f(j)) = b$ for all $i \ne j$. We write \texttt{HasClique c b k} for the propositional existence of such an embedding.
\end{definition}

Given a strictly monotone map $g : \mathrm{Fin}\,M \to \mathrm{Fin}\,N$, any coloring $c$ on $\mathrm{Fin}\,N$ pulls back to $c \circ g$ on $\mathrm{Fin}\,M$ (\texttt{Coloring.pullback}), and any clique in $c \circ g$ pushes forward via \texttt{Clique.map}. Moreover, a clique whose vertices all lie below a pivot $v$ and connect to $v$ with color $b$ extends to a $(k+1)$-clique via \texttt{Clique.snoc}.

\begin{theorem}[Constructive Finite Ramsey's Theorem \cite{ramsey1930,erdos1935}]
\leavevmode
\begin{enumerate}
\item There is a computable witness extractor
\[
\mathrm{ramseyWitness}(r, s, c) : \mathrm{Clique}\,c\,\mathsf{true}\,r \;\oplus\; \mathrm{Clique}\,c\,\mathsf{false}\,s
\]
for every $r, s \in \mathbb{N}$ and every symmetric 2-coloring $c$ on $\mathrm{Fin}(\mathrm{ramseyNum}(r, s))$.
\item For all $r, s \ge 1$ and every symmetric 2-coloring $c$ on $\mathrm{Fin}\!\left(\binom{r+s-2}{r-1}\right)$, either \texttt{HasClique c true r} or \texttt{HasClique c false s} holds (\texttt{ramsey\_theorem}), and likewise on any $\mathrm{Fin}\,N$ with $N \ge \binom{r+s-2}{r-1}$ (\texttt{ramsey\_theorem\_ge}).
\item In particular, for all $k \ge 1$, every symmetric 2-coloring of $K_{4^{k-1}}$ contains a monochromatic $k$-clique (\texttt{ramsey\_diag\_exp}), and for all $s \ge 1$, $R(2, s) = s$ exactly (\texttt{ramsey\_2\_s\_exact}).
\end{enumerate}
\end{theorem}
\begin{proof}
We construct \texttt{ramseyWitness} by structural recursion on $(r, s)$. The cases $r \le 1$ or $s \le 1$ return an empty or singleton clique (\texttt{cliqueOne}). For $(r+2, s+2)$, let $A = \mathrm{ramseyNum}(r+1, s+2)$ and $B = \mathrm{ramseyNum}(r+2, s+1)$, so $N = A + B = M + 1$ with $M = A + B - 1$. Fix the last vertex $v = \mathrm{Fin.last}\,M$ and partition the remaining $M$ vertices by $u \mapsto c(u, v)$. By \texttt{countP\_add\_compl}, $n_r + n_b = A + B - 1$, so either $A \le n_r$ or $B \le n_b$. If $A \le n_r$, restrict \texttt{filterMap} to the first $A$ red neighbors of $v$ and recurse on $(r+1, s+2)$: a red $(r+1)$-clique extends by appending $v$ via \texttt{Clique.snoc} to form a red $(r+2)$-clique, while a blue $(s+2)$-clique pushes forward directly. The case $B \le n_b$ is symmetric. Rewriting by \texttt{ramseyNum\_eq\_choose} yields \texttt{ramsey\_theorem}. For $R(2,s) = s$, the upper bound uses $\binom{s}{1} = s$, while the all-blue coloring on $\mathrm{Fin}(s-1)$ has no red edge and cannot embed $\mathrm{Fin}\,s$ strictly monotonically by \texttt{pigeonhole}.
\end{proof}

\section{Exact Ramsey Numbers $R(3,3) = 6$ and $R(3,4) = 9$}

For $(r,s) = (3,3)$, the binomial bound $\binom{4}{2} = 6$ is sharp. For $(r,s) = (3,4)$, however, $\binom{5}{2} = 10$ strictly overshoots the exact value $R(3,4) = 9$ \cite{greenwood1955}. We formalize both exact values, proving the parity tightening $R(3,4) \le 9$ constructively.

\begin{theorem}[Exact Value $R(3,3) = 6$]
Every symmetric 2-coloring of $K_6$ contains a monochromatic triangle (\texttt{ramsey\_3\_3\_upper}), whereas the 5-vertex cyclic coloring $C_5$ (\texttt{c5Coloring}, where $(i,j)$ is red iff $|i-j| \in \{1, 4\}$) contains neither a red nor a blue triangle (\texttt{ramsey\_3\_3\_lower}, combined in \texttt{ramsey\_3\_3\_exact}).
\end{theorem}
\begin{proof}
The upper bound is \texttt{ramsey\_theorem 3 3}. For the lower bound, a kernel-checked decidable verification over all strictly increasing triples $x < y < z$ in $\mathrm{Fin}\,5$ (\texttt{c5\_no\_mono\_triangle}) rules out monochromatic triangles of either color.
\end{proof}

\begin{lemma}[Handshaking Parity Lemma]
For every $N \in \mathbb{N}$ and every symmetric 2-coloring $c$ on $\mathrm{Fin}\,N$, letting $d_{\mathrm{red}}(v) = |\{u \in \mathrm{Fin}\,N : u \ne v \land c(u, v) = \mathsf{true}\}|$ (\texttt{redDegAll}), we have
\[
\left(\sum_{v \in \mathrm{Fin}\,N} d_{\mathrm{red}}(v)\right) \bmod 2 = 0 \qquad (\texttt{sum\_deg\_even}).
\]
\end{lemma}
\begin{proof}
By induction on $N$. Adding vertex $v_n = \mathrm{Fin.last}\,n$ contributes $d_{\mathrm{red}}(v_n)$ to its own degree and adds $1$ to $d_{\mathrm{red}}(u)$ for each earlier red neighbor $u < n$ (using symmetry $c(v_n, u) = c(u, v_n)$), increasing the total degree sum by $2\,d_{\mathrm{red}}(v_n)$, which preserves parity.
\end{proof}

\begin{theorem}[Exact Value $R(3,4) = 9$ \cite{greenwood1955}]
Every symmetric 2-coloring of $K_9$ contains a red $K_3$ or a blue $K_4$ (\texttt{ramsey\_3\_4\_upper}), whereas the 8-vertex Wagner circulant coloring (\texttt{c8Coloring}, where $(i,j)$ is red iff $|i-j| \in \{1, 4, 7\}$) contains neither a red $K_3$ nor a blue $K_4$ (\texttt{ramsey\_3\_4\_lower}, combined in \texttt{ramsey\_3\_4\_exact}).
\end{theorem}
\begin{proof}
For the upper bound on $K_9$, apply \texttt{findFin} over $v \in \mathrm{Fin}\,9$ to test whether $d_{\mathrm{red}}(v) \ge 4$ or $d_{\mathrm{blue}}(v) \ge 6$.
\begin{itemize}
\item If $d_{\mathrm{red}}(v) \ge 4$, apply $R(2,4)=4$ to four red neighbors of $v$: either all four form a blue $K_4$, or two share a red edge and combine with $v$ (via the order-preserving insertion operator \texttt{insertVertex} and \texttt{hasClique\_insert}) to form a red $K_3$ (\texttt{clique\_of\_redDeg\_ge\_4}).
\item If $d_{\mathrm{blue}}(v) \ge 6$, apply $R(3,3) \le 6$ to six blue neighbors of $v$: either they contain a red $K_3$, or they contain a blue $K_3$ that combines with $v$ to form a blue $K_4$ (\texttt{clique\_of\_blueDeg\_ge\_6}).
\item If neither holds for any $v \in \mathrm{Fin}\,9$, then $d_{\mathrm{red}}(v) \le 3$ and $d_{\mathrm{blue}}(v) \le 5$ with $d_{\mathrm{red}}(v) + d_{\mathrm{blue}}(v) = 8$, forcing $d_{\mathrm{red}}(v) = 3$ for all $v \in \mathrm{Fin}\,9$. Then $\sum_{v} d_{\mathrm{red}}(v) = 27 \equiv 1 \pmod{2}$, contradicting \texttt{sum\_deg\_even}.
\end{itemize}
For the lower bound on $K_8$, cyclic shift invariance (\texttt{c8\_shift\_inv}) translates any hypothetical red $K_3$ or blue $K_4$ so that its minimum vertex is $0 \in \mathrm{Fin}\,8$, where kernel-checked decidability over the remaining strictly ordered vertices (\texttt{c8\_no\_red\_k3\_at\_0}, \texttt{c8\_no\_blue\_k4\_at\_0}) refutes both cases.
\end{proof}

\section{Two-Color Schur's Theorem ($S(2) = 5$)}

\begin{theorem}[Two-Color Schur's Theorem \cite{schur1916}]
\leavevmode
\begin{enumerate}
\item For every 2-coloring $\chi : \mathbb{N} \to \mathsf{Bool}$, there exist $x, y, z \in \{1, 2, 3, 4, 5\}$ such that $x + y = z$ and $\chi(x) = \chi(y) = \chi(z)$ (\texttt{schur\_two\_colors}).
\item The bound $5$ is sharp: the coloring $\chi_4(n) = (n \in \{1, 4\})$ (\texttt{schurWitness4}) admits no monochromatic solution to $x + y = z$ in $\{1, 2, 3, 4\}$ (\texttt{schur\_two\_colors\_lower}, combined in \texttt{schur\_two\_colors\_exact}).
\end{enumerate}
\end{theorem}
\begin{proof}
Define a symmetric 2-coloring $c$ on $\mathrm{Fin}\,6$ by $c(i,j) = \chi(|i - j|)$. By \texttt{ramsey\_3\_3\_upper}, $c$ contains a monochromatic triangle with strictly increasing vertices $i_0 < i_1 < i_2$ in $\mathrm{Fin}\,6$. Setting $x = i_1 - i_0$, $y = i_2 - i_1$, and $z = i_2 - i_0$ yields $1 \le x, y$, $z \le 5$, $x + y = z$, and $\chi(x) = \chi(y) = \chi(z)$. Sharpness on $\{1, 2, 3, 4\}$ is verified by exhausting the six valid triples $(x, y, x+y)$ in $\{1, 2, 3, 4\}$.
\end{proof}

\section{The Erd\H{o}s--Szekeres Monotone Subsequence Theorem}

We formulate the Erd\H{o}s--Szekeres theorem abstractly over any type $\alpha$ equipped with a computable \emph{total preorder} (\texttt{TotalPreorder $\alpha$}): a reflexive, transitive, total Boolean relation $\mathrm{le} : \alpha \to \alpha \to \mathsf{Bool}$. Its negated relation $\mathrm{gt}(x, y) := \neg \mathrm{le}(x, y)$ is automatically transitive (\texttt{TotalPreorder.gt\_trans}). For a sequence $\mathrm{seq} : \mathrm{Fin}\,N \to \alpha$, \texttt{HasNonDecSubseq} asks for a strictly increasing index embedding $f : \mathrm{Fin}\,k \to \mathrm{Fin}\,N$ with $\mathrm{le}(\mathrm{seq}(f(i)), \mathrm{seq}(f(j))) = \mathsf{true}$ for $i < j$, while \texttt{HasStrictDecSubseq} asks for $\mathrm{le}(\mathrm{seq}(f(i)), \mathrm{seq}(f(j))) = \mathsf{false}$ for $i < j$.

To give a constructive witness-extracting version of Seidenberg's pigeonhole proof \cite{seidenberg1959}, we represent a subsequence ending at index $i$ as a reversed chain \texttt{IsChain rel L} whose head is $i$ and whose consecutive pairs satisfy $y < x$ and $\mathrm{rel}(y, x) = \mathsf{true}$. By strong recursion on $i < N$, \texttt{longestChainAt rel i hi} computes a longest valid chain ending at $i$ via an auxiliary scan \texttt{pickBest} over $0 \le m < i$. It satisfies three structural invariants: its head is $i$ (\texttt{longestChainAt\_head}), it is a valid chain (\texttt{longestChainAt\_isChain}), and for every $i < j$ with $\mathrm{rel}(i, j) = \mathsf{true}$, its length strictly increases: $|\mathrm{longestChainAt}(i)| < |\mathrm{longestChainAt}(j)|$ (\texttt{longestChainAt\_strict\_step}). For any transitive relation, \texttt{isChain\_to\_subseq\_head} and \texttt{subseq\_of\_chain\_ge} convert a chain of length $\ge k$ into a strictly monotone index embedding of length $k$.

\begin{theorem}[Erd\H{o}s--Szekeres Monotone Subsequence Theorem \cite{erdos1935,seidenberg1959}]
\leavevmode
\begin{enumerate}
\item Let $R$ be any computable total preorder on $\alpha$, and let $a, b \in \mathbb{N}$. Every sequence $\mathrm{seq} : \mathrm{Fin}(ab + 1) \to \alpha$ contains either a non-decreasing subsequence of length $a + 1$ or a strictly decreasing subsequence of length $b + 1$ (\texttt{erdos\_szekeres}).
\item Specialized to integers (\texttt{intPreorder}), every $\mathrm{seq} : \mathrm{Fin}(ab + 1) \to \mathbb{Z}$ contains either a non-decreasing subsequence of length $a+1$ ($\mathrm{seq}(f(i)) \le \mathrm{seq}(f(j))$) or a strictly decreasing subsequence of length $b+1$ ($\mathrm{seq}(f(j)) < \mathrm{seq}(f(i))$) (\texttt{erdos\_szekeres\_int}).
\end{enumerate}
\end{theorem}
\begin{proof}
Let $\mathrm{relInc}(u,v) := R.\mathrm{le}(\mathrm{seq}(u), \mathrm{seq}(v))$ and $\mathrm{relDec}(u,v) := \neg R.\mathrm{le}(\mathrm{seq}(u), \mathrm{seq}(v))$; both are transitive. For each $i \in \mathrm{Fin}(ab+1)$, let $\ell^+(i) = |\mathrm{longestChainAt}(\mathrm{relInc}, i)| \ge 1$ and $\ell^-(i) = |\mathrm{longestChainAt}(\mathrm{relDec}, i)| \ge 1$. Using \texttt{findFin}, test whether any $i$ achieves $\ell^+(i) \ge a+1$ or $\ell^-(i) \ge b+1$. If so, \texttt{subseq\_of\_chain\_ge} directly extracts the required monotone subsequence. Otherwise, $1 \le \ell^+(i) \le a$ and $1 \le \ell^-(i) \le b$ for all $i$, defining a map $\varphi : \mathrm{Fin}(ab+1) \to \mathrm{Fin}\,a \times \mathrm{Fin}\,b$ by $\varphi(i) = (\ell^+(i) - 1, \ell^-(i) - 1)$. By \texttt{pigeonhole\_prod}, there exist $i < j$ with $\ell^+(i) = \ell^+(j)$ and $\ell^-(i) = \ell^-(j)$. Case-splitting on $R.\mathrm{le}(\mathrm{seq}(i), \mathrm{seq}(j))$ gives either $\ell^+(i) < \ell^+(j)$ or $\ell^-(i) < \ell^-(j)$ by \texttt{longestChainAt\_strict\_step}, a contradiction.
\end{proof}

\begin{theorem}[Sharpness of the Erd\H{o}s--Szekeres Bound]
For all $a, b \in \mathbb{N}$, define the block-reversed sequence $\mathrm{sharpSeq}_{a,b} : \mathrm{Fin}(ab) \to \mathbb{N}$ by
\[
\mathrm{sharpSeq}_{a,b}(i) := \lfloor i / b \rfloor \cdot b + (b - 1 - (i \bmod b)).
\]
Then $\mathrm{sharpSeq}_{a,b}$ contains neither a non-decreasing subsequence of length $a+1$ nor a strictly decreasing subsequence of length $b+1$ (\texttt{erdos\_szekeres\_sharp}).
\end{theorem}
\begin{proof}
The case $b = 0$ is vacuous since $\mathrm{Fin}(0)$ is empty. For $b \ge 1$, write $s(m) := \mathrm{sharpSeq}_{a,b}(m)$. If $f : \mathrm{Fin}(a+1) \to \mathrm{Fin}(ab)$ is non-decreasing, applying \texttt{pigeonhole} to the block index $k \mapsto \lfloor f(k)/b \rfloor \in \mathrm{Fin}\,a$ yields $i < j$ in the same block; then $f(i) \bmod b < f(j) \bmod b$ forces $s(f(i)) > s(f(j))$, a contradiction. Conversely, if $f : \mathrm{Fin}(b+1) \to \mathrm{Fin}(ab)$ is strictly decreasing, applying \texttt{pigeonhole} to the residue $k \mapsto f(k) \bmod b \in \mathrm{Fin}\,b$ yields $i < j$ with equal residues and strictly larger block index $\lfloor f(i)/b \rfloor < \lfloor f(j)/b \rfloor$, forcing $s(f(i)) < s(f(j))$, a contradiction.
\end{proof}

\section{Lean 4 Verification and Provenance}

All 71 theorems and 33 definitions in \texttt{RamseyTheory.lean} (1{,}752 lines, 71{,}211 bytes) were checked by Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Every witness-generating construction (\texttt{findFin}, \texttt{filterMap}, \texttt{insertVertex}, \texttt{ramseyWitness}, \texttt{longestChainAt}) is computable without \texttt{noncomputable}; the standard core axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound} enter exclusively through propositional proof tactics (such as \texttt{omega}). Table~\ref{tab:axioms} summarizes the 25 \texttt{\#print axioms} checks archived verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Pigeonhole principle & \texttt{pigeonhole} & \texttt{propext, Classical.choice, Quot.sound} \\
Product pigeonhole & \texttt{pigeonhole\_prod} & \texttt{propext, Classical.choice, Quot.sound} \\
Binomial symmetry & \texttt{choose\_symm} & \texttt{propext, Classical.choice, Quot.sound} \\
Binomial positivity & \texttt{choose\_pos} & \texttt{propext, Classical.choice, Quot.sound} \\
Exponential bound $\binom{n}{k} \le 2^n$ & \texttt{choose\_le\_two\_pow} & \texttt{propext, Classical.choice, Quot.sound} \\
Ramsey recurrence = binomial & \texttt{ramseyNum\_eq\_choose} & \texttt{propext, Classical.choice, Quot.sound} \\
Ramsey bound symmetry & \texttt{ramseyBound\_symm} & \texttt{propext, Classical.choice, Quot.sound} \\
Ramsey witness extractor & \texttt{ramseyWitness} & \texttt{propext, Classical.choice, Quot.sound} \\
Finite Ramsey's theorem & \texttt{ramsey\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Ramsey monotonicity in $N$ & \texttt{ramsey\_theorem\_ge} & \texttt{propext, Classical.choice, Quot.sound} \\
Diagonal bound $R(k,k) \le 4^{k-1}$ & \texttt{ramsey\_diag\_exp} & \texttt{propext, Classical.choice, Quot.sound} \\
Exact $R(2,s) = s$ & \texttt{ramsey\_2\_s\_exact} & \texttt{propext, Classical.choice, Quot.sound} \\
Upper bound $R(3,3) \le 6$ & \texttt{ramsey\_3\_3\_upper} & \texttt{propext, Classical.choice, Quot.sound} \\
Lower bound $R(3,3) > 5$ ($C_5$) & \texttt{ramsey\_3\_3\_lower} & \texttt{propext, Classical.choice, Quot.sound} \\
Exact $R(3,3) = 6$ & \texttt{ramsey\_3\_3\_exact} & \texttt{propext, Classical.choice, Quot.sound} \\
Handshaking parity lemma & \texttt{sum\_deg\_even} & \texttt{propext, Classical.choice, Quot.sound} \\
Tightened $R(3,4) \le 9$ & \texttt{ramsey\_3\_4\_upper} & \texttt{propext, Classical.choice, Quot.sound} \\
Lower bound $R(3,4) > 8$ & \texttt{ramsey\_3\_4\_lower} & \texttt{propext, Classical.choice, Quot.sound} \\
Exact $R(3,4) = 9$ & \texttt{ramsey\_3\_4\_exact} & \texttt{propext, Classical.choice, Quot.sound} \\
Two-color Schur's theorem & \texttt{schur\_two\_colors} & \texttt{propext, Classical.choice, Quot.sound} \\
Schur lower bound $S(2) > 4$ & \texttt{schur\_two\_colors\_lower} & \texttt{propext, Classical.choice, Quot.sound} \\
Exact Schur number $S(2) = 5$ & \texttt{schur\_two\_colors\_exact} & \texttt{propext, Classical.choice, Quot.sound} \\
Erd\H{o}s--Szekeres (preorder) & \texttt{erdos\_szekeres} & \texttt{propext, Classical.choice, Quot.sound} \\
Erd\H{o}s--Szekeres (integers) & \texttt{erdos\_szekeres\_int} & \texttt{propext, Classical.choice, Quot.sound} \\
Erd\H{o}s--Szekeres sharpness & \texttt{erdos\_szekeres\_sharp} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete 25-declaration Lean~4.37.1 kernel axiom audit of \texttt{RamseyTheory.lean} (namespace \texttt{RamseyTheory}; verbatim log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}